\documentclass[12pt,reqno]{amsart}
\usepackage{pifont}
\usepackage{mathrsfs}
\usepackage{geometry}
\usepackage{titletoc}
\usepackage{stix2}

\usepackage{amsmath}
\usepackage{amssymb} 
\usepackage{enumitem} 
\usepackage{mathtools} 
\usepackage[table]{xcolor} 
\usepackage[all]{xy} 
\usepackage{tikz} 
\usepackage{tikz-cd}
\usepackage{indentfirst} 
\usepackage{babel} 
\usepackage{setspace} 

\usepackage[colorlinks,linkcolor=red,anchorcolor=green,citecolor=blue]{hyperref} 
\hypersetup{linktocpage = true} 

\usepackage{rotating} 

\usepackage{ytableau} 
\usepackage{longtable} 
\newcolumntype{M}[1]{>{\centering\arraybackslash}m{#1}} 

\usepackage{fancyhdr}

\newcommand{\id}{{\rm id}}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem{notation}[thm]{Notation}

\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}

\newcommand{\btheorem}{\begin{thm}}
    \newcommand{\etheorem}{\end{thm}}
\newcommand{\bproposition}{\begin{prop}}
    \newcommand{\eproposition}{\end{prop}}
\newcommand{\bdefinition}{\begin{defn}}
    \newcommand{\edefinition}{\end{defn}}
\newcommand{\bcorollary}{\begin{cor}}
    \newcommand{\ecorollary}{\end{cor}}
\newcommand{\bproof}{\begin{proof}}
    \newcommand{\eproof}{\end{proof}}
\newcommand{\bremark}{\begin{remark}}
    \newcommand{\eremark}{\end{remark}}
\newcommand{\eexample}{\end{example}}
\newcommand{\bexample}{\begin{example}}

\newcommand{\elemma}{\end{lemma}}
\newcommand{\blemma}{\begin{lemma}}

\newcommand{\bnotation}{\begin{notation}}
	\newcommand{\enotation}{\end{notation}}

\newcommand{\sq}{\sqrt{-1}}

\renewcommand{\bar}{\overline}

\renewcommand{\phi}{\varphi}

\newcommand{\beq}{\begin{equation}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\ee}{\end{eqnarray*}}
\newcommand{\be}{\begin{eqnarray*}}

\newcommand{\bd}{\begin{enumerate}}
    \newcommand{\ed}{\end{enumerate}}

\newcommand{\Z}{{\mathbb Z}}

\newcommand{\C}{{\mathbb C}}

\newcommand{\R}{{\mathbb R}}

\newcommand{\HBSC}{\operatorname{HBSC}}
\newcommand{\bpartial}{\bar{\partial}}

\setlist[itemize]{leftmargin=*}
\setlist[enumerate]{leftmargin=*}

\numberwithin{equation}{section} 

\makeatletter

\usepackage{fancyhdr}
\renewcommand{\leq}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\geq}{\geqslant}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\kh}{\hspace*{\fill}}

\title{Complete noncompact K\"{a}hler manifolds with nonnegative holomorphic bisectional curvature and quasi-positive Ricci curvature}

\author{Anrui Wang}

\address{Anrui Wang, Qiuzhen College, Tsinghua University, Beijing, 100084, China}
\email{war25@mails.tsinghua.edu.cn}

\begin{document}

\begin{abstract}

\kh

Let $M$ be a complete noncompact K\"ahler manifold with nonnegative
holomorphic bisectional curvature and quasi-positive Ricci curvature.
We prove that $M$ is simply connected and thus biholomorphic to
$K\times\C^\ell$, where $\ell\ge 1$ is an integer and $K$ is a simply connected
compact Hermitian symmetric space, possibly a point.

This answers Yau's question on the holomorphic fiber bundle structure
of such manifolds in the noncompact case.

\end{abstract}

\maketitle
    \setcounter{tocdepth}{2}

{\small{    \begin{spacing}{1.1} \tableofcontents %
            \dottedcontents{section}[1.8cm]{}{3em}{5pt} %
             \dottedcontents{subsection}[2.5cm]{}{3em}{5pt}
\end{spacing} }}

\section{Introduction}\label{section1}

Throughout this note, all complete manifolds are assumed to be connected, and $n\geq1$ denotes the complex dimension of the manifold under consideration.

In the following, we will consider the noncompact case of a question posed by \mbox{S.-T.~Yau} in his
1982 survey~\cite[pp.~46--47]{Yau82}.

\subsection{Main theorem}

\kh

Yau asked whether every complete K\"ahler manifold with nonnegative
holomorphic bisectional curvature (HBSC) and positive Ricci curvature
is biholomorphic to the total space of a holomorphic fiber bundle
whose base is a compact locally symmetric space and whose fiber is
biholomorphic to a complex Euclidean space.

For noncompact manifolds, we give an affirmative answer to this question under the
weaker assumption of quasi-positive Ricci curvature.

\btheorem\label{E}
Let $(M^n,\omega_g)$ be a complete noncompact K\"ahler manifold. Suppose that the following two conditions hold.

\begin{enumerate}[label=\textup{(\roman*)}]
\item $\HBSC(\omega_g)\geq0$ on $M$, and
\item $g$ has quasi-positive Ricci curvature, i.e., $\Ric(\omega_g)\geq0$
on $M$ and $\Ric(\omega_g)_p>0$ for some $p\in M$.
\end{enumerate}

\begin{flushleft}
Then the following statements hold.	
\end{flushleft}

(1) The manifold $M$ is simply connected.

(2) There exist a simply connected compact Hermitian symmetric space $K$,
possibly a point, and a biholomorphism
\[
    \Phi\colon M\longrightarrow K\times\C^\ell,\qquad
    \ell=n-\dim_{\C}K\geq1.
\]
\etheorem

\bremark Here $\Ric(\omega_g)_p>0$ means that
\[
    -\sq\Ric(\omega_g)_p(V,\bar V)>0
    \qquad\text{for every nonzero } V\in T_p^{1,0}M.
\]
The map $q=\operatorname{pr}_K\circ\Phi\colon M\to K$ is the projection
of a holomorphic fiber bundle with fiber $\C^\ell$ and global
trivialization $\Phi$. The metric on $K$ arising from the initial
isometric splitting~\eqref{eq:initial-product} need not be locally
symmetric~\cite[Remark~1.6]{hexagon:2612.01283v2}.
\eremark

\subsection{Structure of the proof}

\kh

To prove simple connectivity, it suffices to show that each deck
transformation has finite order, since $\pi_1(M)$ is
torsion-free~\cite[Theorem~1.9(5)]{hexagon:2612.01283v2}.

In Section~\ref{sec:main-proof} we use the Ni--Tam splitting~\cite{NiTam03}
to write the universal cover as $K\times S$. The deck group acts by
holomorphic isometries on each factor. Since $K$ is compact, the
induced action on $S$ is properly discontinuous.
We lift $p$ to $(\kappa_p,o)$ and run the K\"ahler--Ricci flow
of~\cite[Theorem~2.1]{hexagon:2612.01283v2} on $S$ using Ni and Tam's
smooth strictly plurisubharmonic weight with bounded gradient.
Even if an induced isometry moves $o$, Bishop--Gromov comparison gives the
required ball-average bound at $o$ for the pullback flow. By
uniqueness~\cite[Proposition~2.13]{hexagon:2612.01283v2}, the deck
action preserves the flow.

By hypothesis~(ii) and the product splitting, the Ricci form on $S$ is positive
definite at $o$. This persists for small positive times, ruling out
a flat de Rham factor. At such times the irreducible factors are
simply connected, complete and noncompact with strictly positive
HBSC~\cite[Propositions~3.1 and~3.6(2)]{hexagon:2612.01283v2}.

In Section~\ref{sec:cyclic} we show that every holomorphic isometry
of such a product has relatively compact orbits. The isometry permutes
the factors, so some positive power acts factorwise. On a single factor,
an orbit with noncompact closure would yield a free, properly discontinuous
$\Z$-action. The quotient would have fundamental group $\Z$, contradicting
Bonnet--Myers in the compact case and OpenAI's uniformization
theorem~\cite[Theorem~1.1]{OpenAI26} in the noncompact case.

We now apply this result to $S$ at a sufficiently small positive time.
For each cyclic subgroup of the deck group, the orbit of $o$ has
compact closure, which is invariant under that subgroup. Proper
discontinuity forces each such subgroup to be finite. Hence $M$ is
simply connected and is biholomorphic to $K\times S$. Since the flow
preserves the complex structure of $S$, uniformizing its irreducible
factors gives the desired biholomorphism $M\to K\times\C^\ell$.

\raggedbottom
\subsection{Notation and conventions}

\kh

Let $X^n$ be a complex manifold with a fixed complex structure $J$. We denote by \(X_{\mathbb R}\) its underlying smooth manifold and by \(T_{\mathbb R}X\) its real tangent bundle. 

In local holomorphic coordinates \((z^i)\), we write
\[
    \partial_i=\frac{\partial}{\partial z^i},\qquad
    \partial_{\bar j}=\frac{\partial}{\partial\bar z^j}.
\]
Note that at each point $x$ in this chart, the vectors $\{\partial_i|_x\}$ and $\{\partial_{\bar j}|_x\}$ form bases of $T_x^{1,0}X$ and $T_x^{0,1}X$, respectively.
We sum over repeated upper and lower indices and use the same notation for real tensors and their complexifications.

\subsubsection{Metrics}

\kh

$\bullet$ For $v\in T_{\C}X=T_{\R}X\otimes_{\R}\C=T^{1,0}X\oplus T^{0,1}X$, write $v=v^{1,0}+v^{0,1}$, where
\[
    v^{1,0}=\tfrac12(v-\sq Jv),\qquad
    v^{0,1}=\tfrac12(v+\sq Jv).
\]

$\bullet$ We take a Hermitian metric $g$ on $T^{1,0}X$ to be complex linear in its first argument.
The associated $J$-invariant Riemannian metric $G$ and fundamental form $\omega_g$ satisfy
\[
    G(a,b)=2\operatorname{Re}g(a^{1,0},b^{1,0}),\qquad
    \omega_g(a,b)=G(Ja,b)
\]
for real tangent vectors $a,b$ at the same point.
For the $\C$-bilinear extension of $G$, we have
\[
    g_{i\bar j}=g(\partial_i,\partial_j)=G(\partial_i,\partial_{\bar j}),
    \qquad \omega_g=\sq g_{i\bar j}\,dz^i\wedge d\bar z^j.
\]

$\bullet$ We call $g$ \textbf{K\"ahler} if $d\omega_g=0$.

$\bullet$ For the Levi--Civita connection $\nabla^G$, our $(1,3)$ and $(0,4)$ curvature tensors are
\begin{align*}
    \operatorname{Rm}_G(a,b)c
    &=\nabla_a^G\nabla_b^G c-\nabla_b^G\nabla_a^G c-\nabla_{[a,b]}^G c,\\
    \mathcal R_G(a,b,c,d)&=\langle\operatorname{Rm}_G(a,b)c,d\rangle_G
\end{align*}
for real vector fields $a,b,c,d$. We omit the subscript $G$ when the metric is clear.

\subsubsection{Holomorphic bisectional curvature}

\kh

Suppose $g$ is \textbf{K\"ahler}. Then the complexified Levi--Civita connection restricts to the Chern connection on $T^{1,0}X$.
With the inverse metric convention $\sum_j g^{i\bar j}g_{k\bar j}=\delta^i_k$, the Chern curvature components are
\begin{align*}
    R_{i\bar j k\bar\ell}
    &=\mathcal R_G(\partial_i,\partial_{\bar j},\partial_k,\partial_{\bar\ell})\\
    &=-\partial_i\partial_{\bar j}g_{k\bar\ell}
      +g^{p\bar q}\cdot \partial_i g_{k\bar q}\cdot\partial_{\bar j}g_{p\bar\ell}.
\end{align*}
The \textbf{Chern--Ricci form} is
\[
    \Ric(\omega_g)=-\sq\partial\bpartial\log\det(g_{k\bar\ell})
    =\sq R_{i\bar j}\,dz^i\wedge d\bar z^j,
\]
where $R_{i\bar j}=g^{k\bar\ell}R_{i\bar j k\bar\ell}
=g^{k\bar\ell}R_{k\bar\ell i\bar j}$.

\bdefinition For $x\in X$ and nonzero $V,W\in T_x^{1,0}X$, the \textbf{holomorphic bisectional curvature} of $g$ in the directions $V$ and $W$ is defined by
\begin{align}
    \HBSC_g(V,W)
    =\frac{\mathcal R_G(V,\bar V,W,\bar W)}{g(V,V)\,g(W,W)}
    =\frac{R_{i\bar j k\bar\ell}\,V^i\overline{V^j}\,W^k\overline{W^\ell}}
           {|V|_g^2\,|W|_g^2}.
\end{align}
It depends only on the complex lines spanned by $V$ and $W$.
We write $\HBSC(\omega_g)\geq0$ if $\HBSC_g(V,W)\geq0$ for every such pair at every point, and similarly for strict positivity.

For nonzero real tangent vectors $a,b\in T_{\R,x}X$, we have 
\[
    \HBSC_g(a^{1,0},b^{1,0})
    =\frac{\mathcal R_G(a,Ja,Jb,b)}{|a|_G^2\,|b|_G^2}.
\]
Indeed, $|a|_G^2=2|a^{1,0}|_g^2$ and
$\mathcal R_G(a,Ja,Jb,b)=4\mathcal R_G(a^{1,0},\overline{a^{1,0}},b^{1,0},\overline{b^{1,0}})$.
\edefinition

\bremark Taking the trace in the last two indices gives $\Ric(\omega_g)\geq0$ whenever $\HBSC(\omega_g)\geq0$.
\eremark

\subsubsection{Traces}

\bnotation For a $(1,1)$-form $A=\sq A_{i\bar j}\,dz^i\wedge d\bar z^j$, its \textbf{trace} with respect to $g$ is
\[
    \operatorname{tr}_{\omega_g}A=g^{i\bar j}A_{i\bar j}.
\]
The form $A$ is real if and only if $(A_{i\bar j})$ is Hermitian, in which case its trace is real.
\enotation

\bremark For a K\"ahler metric $g$, the complex scalar curvature of $\omega_g$ satisfies
\[
    R_{\omega_g}=\operatorname{tr}_{\omega_g}\Ric(\omega_g)=\tfrac12 R_G,
\]
where $R_G=\operatorname{tr}_G\Ric_G$ is the real scalar curvature of the Riemannian metric $G$.
\eremark

\filbreak
\subsubsection{Positive real $(1,1)$-forms}

\bdefinition Let $A=\sq A_{i\bar j}dz^i\wedge d\bar z^j$ be a \textbf{real} $(1,1)$-form on $X$. At each $x\in X$, the associated Hermitian form $A_x^{\mathrm{H}}$ on $T_x^{1,0}X$ is given  by
\[
    A_x^{\mathrm H}(V,W)=-\sq A_x(V,\bar W)
    =A_{i\bar j}(x)\cdot V^i\overline{W^j},
\]
for all $V=V^i\partial_i,W=W^j\partial_j\in T_x^{1,0}X$. For example, we have $(\omega_g)_x^{\mathrm H}(V,W)=g_x(V,W)$.

(1) We say that $A$ is \textbf{semipositive} at $x$, written $A_x\geq0$, if $A_x^{\mathrm H}(V,V)\geq0$ for every vector $V\in T_x^{1,0}X$.

(2) We say that $A$ is \textbf{positive definite} at $x$, written $A_x>0$, if $A_x^{\mathrm H}(V,V)>0$ for every nonzero vector  $V\in T_x^{1,0}X$.

For real $(1,1)$-forms $A,B$, we write $A\geq B$ on $X$ if $(A-B)_x\geq0$ for every $x\in X$, and similarly for $A>B$.
\edefinition

For $v\in T_{\R,x}X$ and $V=v^{1,0}$, we have $v=V+\bar V$ and $Jv=\sq(V-\bar V)$. Thus
\[
    A_x(v,Jv)=2A_x^{\mathrm H}(V,V).
\]
Since $v\mapsto v^{1,0}$ is a real-linear isomorphism, $A_x\ge0$ is equivalent to $A_x(v,Jv)\ge0$ for every nonzero $v\in T_{\R,x}X$.

\bnotation For a real $(1,1)$-form $A$ on $X$, we use the \textbf{complex kernel}
\[
    \ker A_x=\{V\in T_x^{1,0}X:A_x^{\mathrm H}(V,W)=0
                     \text{ for all }W\in T_x^{1,0}X\}.
\]
If $A_x\geq0$, then diagonalizing $A_x^{\mathrm H}$ in a $g$-unitary basis gives
\[
	\ker A_x=\{V\in T_x^{1,0}X:A_x^{\mathrm H}(V,V)=0\}.
\]
\enotation

\subsubsection{Ricci curvature}

Let $g$ be a \textbf{K\"ahler metric} on $X$.

$\bullet$ Fix $x\in X$ and choose a $G$-orthonormal basis $(E_\alpha,JE_\alpha)_{\alpha=1}^n$ of $T_{\R,x}X$. 

$\bullet$ For $a,b\in T_{\R,x}X$, the \textbf{real Ricci tensor} $\Ric_G$ is then given by
\[
    \Ric_G(a,b)=\sum_{\alpha=1}^n\bigl(
    \mathcal R_G(E_\alpha,a,b,E_\alpha)
    +\mathcal R_G(JE_\alpha,a,b,JE_\alpha)\bigr).
\]

$\bullet$ Put $e_\alpha=(E_\alpha-\sq JE_\alpha)/\sqrt{2}$. Then $(e_\alpha)_{\alpha=1}^n$ is a $g$-unitary basis of $T_x^{1,0}X$. 

$\bullet$ For $V,W\in T_x^{1,0}X$, complexifying the above trace gives
\begin{align*}
    \Ric_G(V,\bar W)
    &=\sum_{\alpha=1}^n\bigl(
       \mathcal R_G(e_\alpha,V,\bar W,\bar e_\alpha)
      +\mathcal R_G(\bar e_\alpha,V,\bar W,e_\alpha)\bigr)\\
    &=\sum_{\alpha=1}^n\mathcal R_G(V,\bar W,e_\alpha,\bar e_\alpha)\\
    &=R_{i\bar j}V^i\overline{W^j}
      =-\sq\Ric(\omega_g)(V,\bar W)=\Ric(\omega_g)^{\mathrm H}(V,W).
\end{align*}
Here the first summand vanishes since both $e_\alpha$ and $V$ have type $(1,0)$. In the second summand, skew-symmetry in each pair gives $\mathcal R_G(V,\bar e_\alpha,e_\alpha,\bar W)$. Interchanging the two antiholomorphic arguments by the \textbf{K\"ahler symmetries} gives the second line. The last line then  identifies the \textbf{complex Ricci tensor} $\Ric(\omega_g)^{\mathrm H}$ with the Hermitian form $(V,W)\mapsto\Ric_G(V,\bar W)$ on $T_x^{1,0}X$.

$\bullet$ Note that $\Ric_G(V,W)=0$ for all $V,W\in T_x^{1,0}X$, since in each summand either the first or the last pair consists of two vectors of type $(1,0)$. Hence $\Ric_G$ is $J$-invariant. 

$\bullet$ Writing $V=a^{1,0}$ and $W=b^{1,0}$ for $a,b\in T_{\R,x}X$, and using $(Ja)^{1,0}=\sq V$, we obtain $\Ric_G(a,b)=2\operatorname{Re}\Ric_G(V,\bar W)$ and 
\[
    \Ric(\omega_g)(a,b)=2\operatorname{Re}\Ric(\omega_g)(V,\bar W)
    =2\operatorname{Re}\bigl(\sq\Ric_G(V,\bar W)\bigr)=\Ric_G(Ja,b).
\]
In particular,
\begin{align}
    \Ric_G(a,a)
    &=\Ric(\omega_g)(a,Ja)
      =2\bigl(-\sq\Ric(\omega_g)(V,\bar V)\bigr) \nonumber\\
    &=2\sum_{\alpha=1}^n\mathcal R_G(V,\bar V,e_\alpha,\bar e_\alpha).
    \label{eq:real-complex-ricci}
\end{align}

$\bullet$ Since $G(a,a)=\omega_g(a,Ja)$, for every $c\in\R$ we have the pointwise equivalence
\[
    \Ric(\omega_g)\geq c\,\omega_g
    \quad\Longleftrightarrow\quad
    \Ric_G\geq c\,G .
\]

\bdefinition We say that $g$ has \textbf{positive Ricci curvature at a point} $p\in X$, written $\Ric(\omega_g)_p>0$, if we have 
$-\sq\Ric(\omega_g)_p(V,\bar V)>0$  for every $0\ne V\in T_p^{1,0}X$.
By \eqref{eq:real-complex-ricci}, this is equivalent to $(\Ric_G)_p(v,v)>0$ for every nonzero $v\in T_{\R,p}X$.

We say that $g$ has \textbf{quasi-positive Ricci curvature} if both of the following hold.

(1) $\Ric(\omega_g)_x\geq0$ for every $x\in X$.

(2) There exists a point $p\in X$ such that $\Ric(\omega_g)_p>0$.
\edefinition

\bremark If $\HBSC(\omega_g)\geq0$, then each summand in \eqref{eq:real-complex-ricci} is nonnegative. Thus (1) holds automatically, and (2) is equivalent to $\ker\Ric(\omega_g)_p=\{0\}$ at some point $p\in X$.
At such a point, compactness of the $g_p$-unit sphere gives
\[
    \lambda_p:=\min_{\substack{V\in T_p^{1,0}X\\ |V|_g=1}}
    \bigl(-\sq\Ric(\omega_g)_p(V,\bar V)\bigr)>0 .
\]
Hence $\Ric(\omega_g)_p\geq\lambda_p(\omega_g)_p$. The constant $\lambda_p>0$ may depend on the point $p$.
\eremark

\section{Cyclic groups of holomorphic isometries}\label{sec:cyclic}

For the proof of Theorem~\ref{E}, we study the orbits of the cyclic
group generated by a holomorphic isometry. We first
treat a manifold with strictly positive HBSC. We then pass to finite
products, where mixed bisectional curvatures vanish and an isometry
may permute the factors.

\subsection{Relative compactness under positive bisectional curvature}

\kh

We equip the Riemannian isometry group with the compact-open topology,
i.e., the topology of uniform convergence on compact sets. We write
$\operatorname{cl}_Z A$ for the closure of $A\subseteq Z$ in $Z$.
By a holomorphic isometry of a K\"ahler manifold we mean a
biholomorphic self-map preserving its K\"ahler form.

\blemma\label{lem:cyclic}
Let $(Y^d,\omega_{g_Y})$ be a simply connected complete noncompact
K\"ahler manifold with $d\geq1$ and $\HBSC(\omega_{g_Y})>0$ on $Y$.
Let $G_Y$ be the associated Riemannian metric. For every holomorphic
isometry $f$ of $(Y,\omega_{g_Y})$, the following statements hold.

(1) The cyclic subgroup $\langle f\rangle=\{f^q:q\in\Z\}$ has compact
closure in $\operatorname{Isom}(Y,G_Y)$.

(2) For every $y\in Y$, the orbit $\{f^q(y):q\in\Z\}$ has compact
closure in $Y$.
\elemma

\bproof
\textbf{Step 1. The closure of the cyclic subgroup.}\par\nopagebreak
(1) A holomorphic isometry preserves $G_Y$ since it preserves both
$\omega_{g_Y}$ and the complex structure. Let
$H=\operatorname{cl}_{\operatorname{Isom}(Y,G_Y)}\langle f\rangle$
and denote its identity component by $H^\circ$. By the Myers--Steenrod
theorem~\cite{MyersSteenrod39} and the closed subgroup theorem, $H$
is a Lie group. Its commutator map is continuous and equals $\id_Y$ on
the dense subset $\langle f\rangle\times\langle f\rangle$ of $H\times H$,
so $H$ is abelian.

Since $H$ is locally connected, $H^\circ$ is open in $H$. Thus every
coset of $H^\circ$ meets $\langle f\rangle$, and
$\langle f\rangle\cap H^\circ$ is dense in $H^\circ$. In particular,
$H/H^\circ$ is cyclic with generator $fH^\circ$.

(2) Suppose $H/H^\circ$ is finite of order $m_H$. For $q\in\Z$ we have
$f^q\in H^\circ$ exactly when $m_H$ divides $q$. Thus
$\langle f^{m_H}\rangle=\langle f\rangle\cap H^\circ$ is dense in $H^\circ$.

Let $\mathfrak h$ be the Lie algebra of $H^\circ$. As $H^\circ$ is
abelian, $\exp\colon(\mathfrak h,+)\to H^\circ$ is a homomorphism.
It is a local diffeomorphism at $0$ and hence open by translation.
Its image is an open subgroup of the connected group $H^\circ$,
so $\exp$ is surjective.

If $\Lambda=\ker\exp$ did not span $\mathfrak h$ over $\R$, some nonzero
linear functional $\lambda\colon\mathfrak h\to\R$ would vanish on $\Lambda$.
Since $\exp(\xi)=\exp(\eta)$ implies $\xi-\eta\in\Lambda$, the rule
$\exp(\xi)\mapsto\lambda(\xi)$ would define a surjective homomorphism
$H^\circ\to(\R,+)$, continuous since $\exp$ is an open surjection.
The image of $\langle f^{m_H}\rangle$ would be dense in $\R$, yet every
cyclic subgroup of $\R$ is closed and proper.

Thus $\Lambda$ contains a real basis of $\mathfrak h$. Subtracting
integer multiples of the basis vectors leaves the exponential unchanged,
so the closed parallelepiped spanned by this basis maps onto $H^\circ$.
Hence $H^\circ$ is compact, and $H$ is a union of $m_H$ compact cosets.

(3) If $H/H^\circ$ is infinite, $fH^\circ$ has infinite order. Hence
$\langle f\rangle\cap H^\circ=\{\id_Y\}$, so $H^\circ=\{\id_Y\}$ by
density. Since $H^\circ$ is open, $H$ is discrete and its dense
subgroup $\langle f\rangle$ equals $H$.

\textbf{Step 2. The quotient by a closed discrete infinite cyclic group.}\par\nopagebreak
(4) Suppose for a contradiction that $H/H^\circ$ is infinite.
By Step~1(3), $H=\langle f\rangle\simeq\Z$ is discrete and acts by
holomorphic isometries. Fix $y_0\in Y$ and let $d_{g_Y}$ denote the
distance induced by $G_Y$. We claim that for every compact $D\subseteq Y$,
\begin{equation}\label{eq:cyclic-proper}
    \#\mathcal F_D<\infty,\qquad
    \mathcal F_D:=\{\tau\in H:\tau(D)\cap D\ne\varnothing\}.
\end{equation}
Otherwise, choose pairwise distinct $\tau_N\in\mathcal F_D$ and points $x_N\in D$
with $\tau_N(x_N)\in D$ for all integers $N\geq1$. Put
$A_D=\max_{x\in D}d_{g_Y}(y_0,x)$. Since each $\tau_N$ is an isometry,
\[
\begin{aligned}
    d_{g_Y}(y_0,\tau_N^{-1}(y_0))
    &=d_{g_Y}(y_0,\tau_N(y_0))\\
    &\leq d_{g_Y}(y_0,\tau_N(x_N))+d_{g_Y}(x_N,y_0)\leq 2A_D .
\end{aligned}
\]
Thus $\tau_N$ and $\tau_N^{-1}$ map each closed ball about $y_0$ of radius
$R>0$ into the concentric closed ball of radius $R+2A_D$, uniformly in $N$.

These balls are compact by Hopf--Rinow. Apply Arzel\`a--Ascoli to both
families of $1$-Lipschitz maps. A diagonal argument over positive integer
radii gives a common subsequence. Relabeling it, we have
$\tau_N\to \tau_\infty$ and $\tau_N^{-1}\to k_\infty$ uniformly on compact sets.
Both limits preserve distances. For $y\in Y$, set $z=k_\infty(y)$. Then
\[
    d_{g_Y}(\tau_\infty(z),y)
    \leq d_{g_Y}(\tau_\infty(z),\tau_N(z))+d_{g_Y}(z,\tau_N^{-1}(y))
    \longrightarrow0 .
\]
Thus $\tau_\infty\circ k_\infty=\id_Y$ and similarly
$k_\infty\circ \tau_\infty=\id_Y$. By Myers--Steenrod,
$\tau_\infty\in\operatorname{Isom}(Y,G_Y)$. As $H$ is closed, $\tau_\infty\in H$.
Discreteness forces the subsequence to be eventually constant,
contrary to the choice of the $\tau_N$. This proves~\eqref{eq:cyclic-proper}.

(5) By~\eqref{eq:cyclic-proper}, the action is properly discontinuous.
The stabilizer $\mathcal F_{\{y\}}$ of each $y\in Y$ is finite, hence
trivial since $H\simeq\Z$. Thus the action is free. The quotient map
$\nu\colon Y\to Q=Y/H$ is
open since $\nu^{-1}(\nu(U))=\bigcup_{\tau\in H}\tau(U)$ for every open
$U\subseteq Y$.

Given $y,y'\in Y$, take a compact neighborhood $D$ of $\{y,y'\}$.
For each $\tau\in\mathcal F_D$ with $\tau(y)\ne y'$, choose disjoint open
neighborhoods of $\tau(y)$ and $y'$. By continuity and finiteness of
$\mathcal F_D$, there are open neighborhoods $U,U'\subseteq D$ of
$y,y'$ such that $\tau(U)\cap U'=\varnothing$ for all such $\tau$.
For $\tau\in H\setminus\mathcal F_D$ this follows from $\tau(D)\cap D=\varnothing$.

If $y$ and $y'$ lie in distinct orbits, then $\tau(y)\ne y'$ for every
$\tau\in H$. Thus $\nu(U)$ and $\nu(U')$ are disjoint open neighborhoods
of $\nu(y)$ and $\nu(y')$, so $Q$ is Hausdorff. The images under $\nu$
of a countable basis of $Y$ form a basis of $Q$ since $\nu$ is open
and surjective. Also, $Q$ is connected as the continuous image of $Y$.

For $y'=y$, choose a holomorphic coordinate neighborhood $U_0$ of $y$
in $U\cap U'$. By freeness, $\tau(y)\ne y$ for $\tau\ne\id_Y$, so
$\tau(U_0)\cap U_0=\varnothing$ for every such $\tau$. Applying this to
$(\tau')^{-1}\tau$ for distinct $\tau,\tau'\in H$ shows that the translates of
$U_0$ are pairwise disjoint. They cover $\nu^{-1}(\nu(U_0))$, and each
maps homeomorphically onto $\nu(U_0)$ since $\nu$ is open. Thus $\nu$
is a covering map.

(6) Transfer the coordinates on each such $U_0$ to $\nu(U_0)$.
For two such neighborhoods $U_1,U_2$, let
$s_a=(\nu|_{U_a})^{-1}\colon\nu(U_a)\to U_a$ for $a=1,2$.
Each connected component $B$ of $\nu(U_1)\cap\nu(U_2)$ is open
since $Q$ is locally Euclidean. Fix $z\in B$. As $s_1(z)$ and $s_2(z)$
lie in the same orbit, $s_2(z)=\tau(s_1(z))$ for some $\tau\in H$.
On $B$, both $s_2$ and $\tau\circ s_1$ lift the inclusion $B\hookrightarrow Q$,
so $s_2=\tau\circ s_1$ on $B$ by uniqueness of lifts.
The transition map is $\tau|_{s_1(B)}$ expressed in the coordinates of
$U_1$ and $U_2$, hence is holomorphic. This defines a complex structure
on $Q$. Since $\tau^*\omega_{g_Y}=\omega_{g_Y}$, we have
$s_2^*\omega_{g_Y}=s_1^*\omega_{g_Y}$ on $B$.
The local forms therefore glue to a K\"ahler form $\omega_{g_Q}$ on $Q$,
making $\nu$ a local holomorphic isometry. Hence
\[
    \nu^*\omega_{g_Q}=\omega_{g_Y},\qquad \HBSC(\omega_{g_Q})>0 .
\]
Every geodesic of $Q$ extends to all real times by lifting its initial
data to $Y$ and projecting the resulting complete geodesic. Thus $g_Q$
is complete.

Put $q_0=\nu(y_0)$. Each $\tau\in H$ is a deck transformation. Conversely,
since $\nu^{-1}(q_0)=H\cdot y_0$, every deck transformation agrees
with some $\tau\in H$ at $y_0$, hence on $Y$ by uniqueness of lifts.
As $Y$ is simply connected, $\nu$ is a universal cover, so
\begin{equation}\label{eq:quotient-pi}
    \pi_1(Q,q_0)\simeq\operatorname{Deck}(\nu)=H\simeq\Z .
\end{equation}

\textbf{Step 3. Excluding both possibilities for the quotient.}\par\nopagebreak
(7) Suppose $Q$ is compact. Let $G_Q$ be the Riemannian metric
associated with $g_Q$. By~\eqref{eq:real-complex-ricci}, strict positivity
of the HBSC gives $\Ric_{G_Q}>0$. On the compact $G_Q$-unit tangent
bundle, $v\mapsto\Ric_{G_Q}(v,v)$ has a positive minimum $\delta_Q$.
Thus $\Ric_{G_Q}\geq\delta_Q G_Q$, so $\pi_1(Q,q_0)$ is finite by
Bonnet--Myers~\cite{Petersen16}, contrary to~\eqref{eq:quotient-pi}.

(8) Suppose $Q$ is noncompact. It is a complete K\"ahler manifold
of complex dimension $d$ with strictly positive HBSC. OpenAI's
uniformization theorem~\cite[Theorem~1.1]{OpenAI26} requires no
assumption on the fundamental group. Applied to $Q$ itself, it gives
a biholomorphism $Q\to\C^d$, contradicting~\eqref{eq:quotient-pi}.

Consequently $H/H^\circ$ is finite, so $H$ is compact by Step~1(2),
proving assertion (1). For $y\in Y$, evaluation at $y$ is continuous
on $H$. Hence $H\cdot y$ is compact and contains $\langle f\rangle\cdot y$
as a dense subset. Thus $\operatorname{cl}_Y\{f^q(y):q\in\Z\}=H\cdot y$,
proving assertion (2).
\eproof

\subsection{Factor permutations and compact orbit closures on products}

\kh\\*
We recover the tangent spaces of the factors from the curvature of the
product. This reduces the study of orbits to Lemma~\ref{lem:cyclic}
even when some of the factors are isometric. In this subsection we
use the differentials of holomorphic maps on $(1,0)$ tangent spaces.

\blemma\label{lem:product}
Let $r\geq1$ be an integer. For $1\leq\alpha\leq r$, let
$(S_\alpha,\omega_{g_\alpha})$ be a simply connected complete noncompact
K\"ahler manifold of positive complex dimension with
$\HBSC(\omega_{g_\alpha})>0$ on $S_\alpha$. Set
\[
    P=\prod_{\alpha=1}^r S_\alpha,\qquad
    \omega_{g_P}=\sum_{\alpha=1}^r\operatorname{pr}_\alpha^*\omega_{g_\alpha},
\]
where $\operatorname{pr}_\alpha\colon P\to S_\alpha$ is the projection.
Let $\mathcal E_\alpha\subseteq T^{1,0}P$ be the subbundle tangent to the
$\alpha$-th factor. At $x=(x_\alpha)_{\alpha=1}^r\in P$,
$(d\operatorname{pr}_\alpha)_x$ identifies $\mathcal E_\alpha(x)$
isometrically with $T_{x_\alpha}^{1,0}S_\alpha$ and vanishes on
$\mathcal E_\beta(x)$ for $\beta\ne\alpha$.
Let $u$ be a holomorphic isometry of $(P,\omega_{g_P})$. Then the
following statements hold.

(1) There is a permutation $\sigma$ of $\{1,\ldots,r\}$ such that
\[
    (du)_x \mathcal E_\alpha(x)=\mathcal E_{\sigma(\alpha)}(u(x))
    \qquad (x\in P,\ 1\leq\alpha\leq r).
\]

(2) Let $m\geq1$ be the order of $\sigma$. Then there are holomorphic
isometries $f_\alpha$ of $(S_\alpha,\omega_{g_\alpha})$ such that, for
every $(x_\alpha)_{\alpha=1}^r\in P$,
\[
    u^m\bigl((x_\alpha)_{\alpha=1}^r\bigr)
    =\bigl(f_\alpha(x_\alpha)\bigr)_{\alpha=1}^r.
\]

(3) For each $x\in P$, the orbit $\{u^q(x):q\in\Z\}$ has compact
closure in $P$.
\elemma

\bproof
\textbf{Step 1. Recovering the factor distributions from the curvature.}\par\nopagebreak
(1) Let $G_P$ and $G_\alpha$ be the Riemannian metrics associated with
$g_P$ and $g_\alpha$, respectively. Fix $x=(x_\alpha)_{\alpha=1}^r\in P$.
We have the $g_P$-orthogonal decomposition
\[
    T_x^{1,0}P=\bigoplus_{\alpha=1}^r \mathcal E_\alpha(x).
\]
For $V,W\in T_x^{1,0}P$ put
$V_\alpha=(d\operatorname{pr}_\alpha)_x V$ and
$W_\alpha=(d\operatorname{pr}_\alpha)_x W$.
The Levi--Civita connection of $G_P$ is the product connection, so
\begin{equation}\label{eq:product-curvature}
    (\mathcal R_{G_P})_x(V,\bar V,W,\bar W)
    =\sum_{\alpha=1}^r(\mathcal R_{G_\alpha})_{x_\alpha}
                         (V_\alpha,\bar V_\alpha,W_\alpha,\bar W_\alpha).
\end{equation}
For $V_\alpha,W_\alpha\ne0$, the $\alpha$-th term is
$\HBSC_{g_\alpha}(V_\alpha,W_\alpha)\,|V_\alpha|_{g_\alpha}^2
|W_\alpha|_{g_\alpha}^2>0$. If either component is zero, the term
vanishes by multilinearity.

(2) For $V\ne0$ define
\[
    \mathcal Z_x(V)=\{W\in T_x^{1,0}P:
        (\mathcal R_{G_P})_x(V,\bar V,W,\bar W)=0\}.
\]
By~\eqref{eq:product-curvature}, $W$ belongs to $\mathcal Z_x(V)$
exactly when $W_\alpha=0$ for every $\alpha$ with $V_\alpha\ne0$. Hence
\[
    \mathcal Z_x(V)=\bigoplus_{\alpha:V_\alpha=0} \mathcal E_\alpha(x),\qquad
    \mathcal Z_x(V)^\perp=\bigoplus_{\alpha:V_\alpha\ne0} \mathcal E_\alpha(x),
\]
where orthogonality is taken with respect to $g_P$ and an empty sum
is the zero subspace. Since $V\ne0$, each $\mathcal Z_x(V)^\perp$
is a direct sum of one or more factor subspaces. Taking
$0\ne V\in\mathcal E_\alpha(x)$ gives $\mathcal Z_x(V)^\perp=\mathcal E_\alpha(x)$.
The factor subspaces are nonzero and pairwise orthogonal, so none
contains another. They are therefore precisely the minimal members
under inclusion of $\{\mathcal Z_x(V)^\perp:V\ne0\}$.

\textbf{Step 2. The permutation is independent of the point.}\par\nopagebreak
(3) Put $y=u(x)$ and let $A=(du)_x\colon T_x^{1,0}P\to T_y^{1,0}P$.
Since $u$ is a holomorphic isometry, $A$ is unitary and $u$ preserves
$\mathcal R_{G_P}$. Thus for every $V\ne0$,
\[
    A\mathcal Z_x(V)=\mathcal Z_y(AV),\qquad
    A\bigl(\mathcal Z_x(V)^\perp\bigr)=\mathcal Z_y(AV)^\perp.
\]
By the second identity, $A$ maps the family of orthogonal complements
in Step~1(2) at $x$ bijectively onto the one at $y$. It preserves
inclusion in both directions and hence takes minimal members to
minimal members. This gives a unique permutation $\sigma_x$
with $A\mathcal E_\alpha(x)=\mathcal E_{\sigma_x(\alpha)}(y)$ for all $\alpha$,
even when several factors are isometric.

(4) Fix $\alpha$ and choose a smooth local $g_P$-unit section $\mathcal V$ of
$\mathcal E_\alpha$ near $x$. For each $\beta$ the function
\[
    x'\longmapsto
    \left|(d\operatorname{pr}_\beta)_{u(x')}(du)_{x'}\mathcal V(x')\right|_{g_\beta}^2
\]
is continuous. The vector $(du)_{x'}\mathcal V(x')$ is a unit vector in
$\mathcal E_{\sigma_{x'}(\alpha)}(u(x'))$, so the function takes the value $1$
if $\sigma_{x'}(\alpha)=\beta$ and $0$ otherwise.
Thus $x\mapsto\sigma_x(\alpha)$ is locally constant for each $\alpha$.
Since $P$ is connected, all $\sigma_x$ equal a single permutation
$\sigma$, proving assertion~(1).

\textbf{Step 3. Passing to a power and recovering the full orbit.}\par\nopagebreak
(5) The chain rule and $\sigma^m=\id$ give
\[
    \bigl(d(u^m)\bigr)_x \mathcal E_\beta(x)=\mathcal E_\beta(u^m(x))
    \qquad (x\in P,\ 1\leq\beta\leq r).
\]
For fixed $\alpha$, the $(1,0)$ tangent space to the fiber of
$\operatorname{pr}_\alpha$ through $x$ is
$\ker(d\operatorname{pr}_\alpha)_x=\bigoplus_{\beta\ne\alpha}\mathcal E_\beta(x)$.
Thus $\bigl(d(u^m)\bigr)_x$ maps this space onto
$\ker(d\operatorname{pr}_\alpha)_{u^m(x)}$. The restriction of
$\operatorname{pr}_\alpha\circ u^m$ to each fiber is therefore holomorphic
with zero differential. Each fiber is connected, being a product of the
other factors (a point if $r=1$), so the restriction is constant. Hence
\[
    \operatorname{pr}_\alpha\circ u^m=f_\alpha\circ\operatorname{pr}_\alpha
\]
for a unique map $f_\alpha\colon S_\alpha\to S_\alpha$.
Fixing a point in each of the other factors gives a holomorphic
section $\iota_\alpha\colon S_\alpha\to P$ of $\operatorname{pr}_\alpha$.
Thus $f_\alpha=\operatorname{pr}_\alpha\circ u^m\circ\iota_\alpha$
is holomorphic and independent of the points chosen.

Since $d(u^{-m})$ also preserves each factor subbundle, the same
argument gives a holomorphic map $\widetilde f_\alpha\colon S_\alpha\to S_\alpha$
such that
\[
    \operatorname{pr}_\alpha\circ u^{-m}
    =\widetilde f_\alpha\circ\operatorname{pr}_\alpha.
\]
Consequently
\[
    \widetilde f_\alpha\circ f_\alpha\circ\operatorname{pr}_\alpha
    =\operatorname{pr}_\alpha\circ u^{-m}\circ u^m
    =\operatorname{pr}_\alpha .
\]
Surjectivity of $\operatorname{pr}_\alpha$ gives
$\widetilde f_\alpha\circ f_\alpha=\id_{S_\alpha}$. Reversing the order
gives $f_\alpha\circ\widetilde f_\alpha=\id_{S_\alpha}$.
Thus $f_\alpha$ is a biholomorphism with inverse $\widetilde f_\alpha$.
For $\beta\ne\alpha$,
$\operatorname{pr}_\beta\circ u^m\circ\iota_\alpha
=f_\beta\circ\operatorname{pr}_\beta\circ\iota_\alpha$ is constant.
Pulling back the product form therefore gives
\[
    f_\alpha^*\omega_{g_\alpha}=\iota_\alpha^*(u^m)^*\omega_{g_P}
                     =\iota_\alpha^*\omega_{g_P}=\omega_{g_\alpha}.
\]
This proves assertion (2).

(6) Fix $x=(x_\alpha)_{\alpha=1}^r\in P$. For each $\alpha$ set
\[
    D_\alpha=\operatorname{cl}_{S_\alpha}\{f_\alpha^s(x_\alpha):s\in\Z\}.
\]
By Lemma~\ref{lem:cyclic}(2), every $D_\alpha$ is compact. For any
$q\in\Z$, write $q=ms+a$ with $s,a\in\Z$ and $0\leq a<m$.
Since $u^{-m}$ acts by the maps $f_\alpha^{-1}$, we have for every such $q$
\[
    (u^m)^s(x)=
    \bigl(f_\alpha^s(x_\alpha)\bigr)_{\alpha=1}^r\in\prod_{\alpha=1}^r D_\alpha,
    \qquad
    u^q(x)=u^a\bigl((u^m)^s(x)\bigr).
\]
Therefore
\[
    \{u^q(x):q\in\Z\}
    \subseteq\bigcup_{a=0}^{m-1}u^a\left(\prod_{\alpha=1}^r D_\alpha\right).
\]
The right-hand side is a finite union of continuous images of the
compact set $\prod_{\alpha=1}^r D_\alpha$. It is therefore compact
and closed in $P$, so it contains the orbit closure as a closed
subset. This proves assertion (3).
\eproof

\newpage
\section{Proof of the main theorem}\label{sec:main-proof}

\btheorem[$\,=\,$ Theorem~\ref{E}]\label{thm:main-restated}
Let $(M^n,\omega_g)$ be a complete noncompact K\"ahler manifold. Suppose that the following two conditions hold.

\begin{enumerate}[label=\textup{(\roman*)}]
\item $\HBSC(\omega_g)\geq0$ on $M$, and
\item $g$ has quasi-positive Ricci curvature, i.e., $\Ric(\omega_g)\geq0$
on $M$ and $\Ric(\omega_g)_p>0$ for some $p\in M$.
\end{enumerate}

\begin{flushleft}
Then the following statements hold.
\end{flushleft}

(1) The manifold $M$ is simply connected.

(2) There exist a simply connected compact Hermitian symmetric space $K$,
possibly a point, and a biholomorphism
\[
    \Phi\colon M\longrightarrow K\times\C^\ell,\qquad
    \ell=n-\dim_{\C}K\geq1.
\]
\etheorem

\noindent\textit{Proof.}
Fix $p$ as in (ii). We split the universal cover of $M$ and study
the induced deck action on the noncompact factor $S$. We will show
that this action preserves the K\"ahler--Ricci flow on $S$. Applying
Lemma~\ref{lem:product} to the de Rham decomposition at a small
positive time will then give a relatively compact orbit in $S$ for
each cyclic subgroup.

\subsection{The splitting of the universal cover and the deck action}

\kh\par\nopagebreak
\textbf{Step 1. The initial holomorphic isometric splitting.}\par\nopagebreak
(1) Let $\pi\colon\widetilde M\to M$ be a universal cover. Lifting
holomorphic charts to the sheets over evenly covered neighborhoods
makes $\pi$ a local biholomorphism. Put $\widetilde g=\pi^*g$.
Then $\omega_{\widetilde g}=\pi^*\omega_g$ is K\"ahler, and the local
isometry $\pi$ gives $\HBSC(\omega_{\widetilde g})\geq0$.

Each geodesic of $\widetilde M$ projects to a geodesic of $M$.
Since $g$ is complete, the projected geodesic extends to all of
$\mathbb R$. Lift this extension to $\widetilde M$ with the same
initial point as the original geodesic. The lift is a geodesic
because $\pi$ is a local isometry, and it extends the original geodesic
by uniqueness of path lifting. Hence $\widetilde g$ is complete by
Hopf--Rinow. Also, $\widetilde M$ is noncompact since it maps onto $M$.

(2) Thus $(\widetilde M,\omega_{\widetilde g})$ satisfies the hypotheses
of the Ni--Tam splitting theorem~\cite[Theorem~4.2(i) and
Remark~4.1(a),(c)]{NiTam03}. As stated in~\cite[Theorem~1.1]{hexagon:2612.01283v2},
there is a biholomorphism $\widetilde\Phi\colon\widetilde M\to K\times S$ with
\begin{equation}\label{eq:initial-product}
    \omega_{\widetilde g}=\widetilde\Phi^*
    \bigl(P_K^*\omega_{g_K}+P_S^*\omega_{g_S}\bigr),
\end{equation}
where $P_K\colon K\times S\to K$ and $P_S\colon K\times S\to S$ are
the projections. Both factors are complete with nonnegative HBSC.
They are simply connected since
$\pi_1(K)\times\pi_1(S)\simeq\pi_1(\widetilde M)=\{1\}$.

The compact factor $K$ may be a point, in which case its curvature
condition is vacuous. Otherwise we identify $K$ biholomorphically
with a simply connected compact Hermitian symmetric space and transport
$\omega_{g_K}$ by this identification. The induced metric $g_K$ need
not be locally symmetric~\cite[Remark~1.6]{hexagon:2612.01283v2}.

The factor $S$ is noncompact, so $\ell=\dim_{\C}S=n-\dim_{\C}K\geq1$.

Let $G_S$ be the Riemannian metric associated with $g_S$. The
splitting theorem also gives a smooth real function $\psi$ on $S$
satisfying
\begin{equation}\label{eq:weight}
    \sq\partial\bpartial\psi>0,\qquad
    A_\psi:=\sup_S|d\psi|_{G_S}<\infty .
\end{equation}
We use strict plurisubharmonicity in Step~2 and the gradient bound
in Step~3.

\textbf{Step 2. The induced action on the noncompact factor.}\par\nopagebreak
(3) In product coordinates the universal covering is
$\Pi=\pi\circ\widetilde\Phi^{-1}\colon K\times S\to M$. Write
$\Gamma=\operatorname{Deck}(\Pi)$, with $\gamma\delta=\gamma\circ\delta$.
Since $\Pi\circ\widetilde\Phi=\pi$, conjugation by $\widetilde\Phi$
identifies $\operatorname{Deck}(\pi)$ with $\Gamma$.

Each $\gamma\in\Gamma$ is biholomorphic since $\Pi$ is locally
biholomorphic and $\Pi\circ\gamma=\Pi$. Thus by~\eqref{eq:initial-product},
\[
    \gamma^*\Pi^*\omega_g=\Pi^*\omega_g=P_K^*\omega_{g_K}+P_S^*\omega_{g_S}.
\]
As in~\cite[Section~4.C.2, (4.6)]{hexagon:2612.01283v2}, we claim that
there are holomorphic isometries $a_\gamma$ of $(K,\omega_{g_K})$ and
$b_\gamma$ of $(S,\omega_{g_S})$ such that
\begin{equation}\label{eq:deck-factors}
    \gamma(\kappa,z)=(a_\gamma(\kappa),b_\gamma(z))
    \qquad ((\kappa,z)\in K\times S).
\end{equation}

Fix $\gamma\in\Gamma$. For $z\in S$ define $f_{\gamma,z}\colon K\to S$ by
$f_{\gamma,z}(\kappa)=P_S(\gamma(\kappa,z))$. Since $f_{\gamma,z}$ is
holomorphic, $\psi\circ f_{\gamma,z}$ is plurisubharmonic on $K$,
hence constant by compactness and the maximum principle. Thus
\[
    0=\sq\partial\bpartial(\psi\circ f_{\gamma,z})
      =f_{\gamma,z}^*(\sq\partial\bpartial\psi).
\]
Evaluating on $(V,\bar V)$ for $V\in T_\kappa^{1,0}K$ and using
\eqref{eq:weight} gives $(df_{\gamma,z})_\kappa V=0$.
Thus $f_{\gamma,z}$ is constant on $K$. Denote its value by
$b_\gamma(z)$. Fixing $\kappa$ shows that $b_\gamma$ is holomorphic.

At $x=(\kappa,z)$ the two kernels in $T_x^{1,0}(K\times S)$ are
\[
    \ker(dP_S)_x=T_\kappa^{1,0}K\oplus\{0\},\qquad
    \ker(dP_K)_x=\{0\}\oplus T_z^{1,0}S.
\]
Differentiating $P_S\circ\gamma=b_\gamma\circ P_S$ shows that
$(d\gamma)_x$ maps $\ker(dP_S)_x$ into $\ker(dP_S)_{\gamma(x)}$.
The image has dimension $\dim_{\C}K$ since $(d\gamma)_x$ is invertible,
so it equals $\ker(dP_S)_{\gamma(x)}$. Taking orthogonal complements
for the product metric and using the unitarity of $(d\gamma)_x$ gives
\[
    (d\gamma)_x\bigl(\ker(dP_K)_x\bigr)=\ker(dP_K)_{\gamma(x)}.
\]
Thus the restriction of $P_K\circ\gamma$ to each connected slice
$\{\kappa\}\times S$ has zero differential. Its constant value
defines $a_\gamma(\kappa)$, proving~\eqref{eq:deck-factors}.

Restriction to the slices shows that $a_\gamma,b_\gamma$ are holomorphic
and preserve $\omega_{g_K},\omega_{g_S}$, respectively. By~\eqref{eq:deck-factors},
$a_{\gamma\delta}=a_\gamma\circ a_\delta$ and
$b_{\gamma\delta}=b_\gamma\circ b_\delta$. In particular,
$a_{\gamma^{-1}}=a_\gamma^{-1}$ and $b_{\gamma^{-1}}=b_\gamma^{-1}$.

(4) For every compact subset $D\subseteq S$ we have
\begin{equation}\label{eq:deck-proper}
    \#\{\gamma\in\Gamma:b_\gamma(D)\cap D\ne\varnothing\}<\infty .
\end{equation}
Indeed, $K\times D$ is compact and, since $a_\gamma(K)=K$,
\[
    \gamma(K\times D)\cap(K\times D)
    =K\times\bigl(b_\gamma(D)\cap D\bigr).
\]
If~\eqref{eq:deck-proper} failed, we could choose pairwise distinct
$\gamma_N\in\Gamma$ and $x_N,y_N\in K\times D$ with $y_N=\gamma_N(x_N)$.
Passing to a common subsequence, assume that $x_N\to x$ and $y_N\to y$.
Since $\Pi(x_N)=\Pi(y_N)$, we have $\Pi(x)=\Pi(y)$.

Choose a connected evenly covered neighborhood $U$ of $\Pi(x)$.
The sheets $U_x,U_y$ through $x,y$ may coincide. Deck transformations
permute the sheets since these are the components of $\Pi^{-1}(U)$.
For all large $N$, we have $x_N\in U_x$ and $y_N\in U_y$, whence
\[
    \gamma_N(U_x)=U_y,\qquad
    \gamma_N|_{U_x}=(\Pi|_{U_y})^{-1}\circ(\Pi|_{U_x}).
\]
By uniqueness of lifts, these $\gamma_N$ agree everywhere, a contradiction.
Thus~\eqref{eq:deck-proper} counts elements of $\Gamma$ even if they
induce the same map on $S$.

(5) Fix $x_p=(\kappa_p,o)\in\Pi^{-1}(p)$. Given $x,y$ in any one fiber,
simple connectivity of $K\times S$ gives a lift of $\Pi$ through itself
sending $x$ to $y$. The lift with $x,y$ interchanged is its inverse
by uniqueness of lifts. A deck transformation fixing a point agrees
there with the identity lift and hence everywhere. Thus $\Gamma$
acts freely and transitively on each fiber.

For a loop $c\colon[0,1]\to M$ based at $p$, let
$\widetilde c\colon[0,1]\to K\times S$ be its lift under $\Pi$ with
$\widetilde c(0)=x_p$. There is a unique $\gamma\in\Gamma$ such that
$\widetilde c(1)=\gamma(x_p)$. By homotopy lifting, the endpoint
varies continuously in the discrete fiber $\Pi^{-1}(p)$ during a
based homotopy, so $[c]\mapsto\gamma$ is well defined.

We use $[c_1][c_2]=[c_1*c_2]$, where $c_1*c_2$ traverses $c_1$
first and then $c_2$. If $[c_1],[c_2]$ correspond to $\gamma,\delta$,
the lift of $c_1*c_2$ from $x_p$ follows $\widetilde c_1$ and then
$\gamma\circ\widetilde c_2$. Its endpoint is
$\gamma(\delta(x_p))=(\gamma\delta)(x_p)$, so the correspondence
is a homomorphism.

Every $\gamma\in\Gamma$ arises by projecting a path from $x_p$ to
$\gamma(x_p)$. If $[c]$ lies in the kernel, then $\widetilde c$ is
a loop at $x_p$. Since $K\times S$ is simply connected, a based
null-homotopy of $\widetilde c$ projects to one of $c$. Thus $[c]=1$,
proving injectivity. Hence $\pi_1(M,p)\simeq\Gamma$.

Since $M$ is complete and noncompact with $\HBSC(\omega_g)\geq0$,
we obtain from~\cite[Theorem~1.9(5)]{hexagon:2612.01283v2} that
\begin{equation}\label{eq:torsion}
    \Gamma\ \text{is torsion-free}.
\end{equation}
It therefore suffices to find, for each $\gamma\in\Gamma$, a nonempty
compact set $D_\gamma\subseteq S$ with $b_\gamma(D_\gamma)=D_\gamma$.
Indeed,~\eqref{eq:deck-proper} with $D=D_\gamma$ then gives finiteness
of $\langle\gamma\rangle$, so $\gamma$ is the identity
by~\eqref{eq:torsion}. We construct $D_\gamma$ in Step~7.

\subsection{Invariance of the K\"ahler--Ricci flow under holomorphic isometries}

\kh\par\nopagebreak
\textbf{Step 3. Constructing the flow on $S$ with base point $o$.}\par\nopagebreak
(6) Recall that $x_p=(\kappa_p,o)$ is the lift of $p$ chosen in
Step~2. Write $d_{g_S}$ for the distance induced by $G_S$. For $x\in S$
and radius $L>0$, put
\[
    B_{g_S}(x,L)=\{z\in S:d_{g_S}(x,z)<L\},\qquad
    dV_{g_S}=\frac{\omega_{g_S}^{\ell}}{\ell!}.
\]
In Steps~3 and~4 we take all ball averages with respect to the initial
metric $g_S$, with $\operatorname{Vol}_{g_S}B_{g_S}(x,L)
=\int_{B_{g_S}(x,L)}dV_{g_S}$.
By completeness, a minimizing geodesic joins $o$ to any $z\in S$.
Integrating the bound on
$|d\psi|_{G_S}$ in~\eqref{eq:weight} along this geodesic gives
\[
    \psi(z)\leq\psi(o)+A_\psi d_{g_S}(o,z)
    \leq C_\psi(1+d_{g_S}(o,z)),\qquad
    C_\psi=\max\{1,|\psi(o)|,A_\psi\}.
\]
Together with $\sq\partial\bpartial\psi>0$ from~\eqref{eq:weight},
this gives the weight condition in~\cite[(2.1)]{hexagon:2612.01283v2}.
Since $(S,\omega_{g_S})$ is complete and noncompact of complex
dimension $\ell\geq1$ with $\HBSC(\omega_{g_S})\geq0$, we can apply
\cite[Theorem~2.1]{hexagon:2612.01283v2} to $(S,\omega_{g_S},o,\psi)$.

(7) Let $h_t$ be the resulting K\"ahler--Ricci flow on the fixed
complex manifold $S$ and put $\omega_t=\omega_{h_t}$. The flow is
smooth up to $t=0$ and complete for every $t\geq0$. For $t\geq0$,
with the time derivative at $0$ taken from the right, we have
\begin{equation}\label{eq:flow-on-S}
\begin{aligned}
    \omega_0&=\omega_{g_S}, &\partial_t\omega_t&=-\Ric(\omega_t),\\
    0&<\omega_t\leq\omega_{g_S}, &\HBSC(\omega_t)&\geq0.
\end{aligned}
\end{equation}
Nonnegative HBSC gives $\Ric(\omega_t)\geq0$, hence
$R_{\omega_t}=\operatorname{tr}_{\omega_t}\Ric(\omega_t)\geq0$.
By~\eqref{eq:flow-on-S}, the $\ell$ eigenvalues of $h_t$ relative to
$g_S$ lie in $(0,1]$. Their product is $\omega_t^\ell/\omega_{g_S}^\ell$,
so the logarithmic volume loss satisfies
\[
    \rho(z,t):=\log\frac{\omega_{g_S}^{\ell}(z)}{\omega_t^{\ell}(z)}
    \geq0 .
\]
By~\cite[Theorem~2.1(6), (2.5)]{hexagon:2612.01283v2}, for every finite
$T>0$ there is a constant $C_T>0$ such that for all radii $L\geq1$,
\begin{equation}\label{eq:initial-average}
    \sup_{0\leq t\leq T}
    \frac{1}{\operatorname{Vol}_{g_S} B_{g_S}(o,L)}
    \int_{B_{g_S}(o,L)}\rho(z,t)\,dV_{g_S}(z)\leq C_T L .
\end{equation}
Here $C_T$ can be chosen to depend only on $\ell,T$ and the constants
$C_u,C_{\sigma_o},C_{\log}$ of~\cite[Lemmas~2.2--2.4]{hexagon:2612.01283v2}.
The constant $C_u$ comes from the exhaustion estimates. The other two
refer to a single holomorphic $\ell$-form $\sigma_o$ on $S$ chosen
as in~\cite[Lemma~2.3]{hexagon:2612.01283v2} with $\sigma_o(o)\ne0$.
With $\log 0=-\infty$, the function $\log|\sigma_o|_{g_S}^2$ is
locally integrable and satisfies
$\log|\sigma_o(z)|_{g_S}^2\leq C_{\sigma_o}(1+d_{g_S}(o,z))$.
The average of its absolute value over $B_{g_S}(o,L)$ is at most
$C_{\log}L$ for $L\geq1$.

\textbf{Step 4. Comparing the flow with its pullback.}\par\nopagebreak
(8) Fix a time-independent holomorphic isometry $b$ of
$(S,\omega_{g_S})$. Put $\widehat h_t=b^*h_t$ and
$\widehat\omega_t=\omega_{\widehat h_t}=b^*\omega_t$.
Since $b$ is a fixed biholomorphism, $(\widehat\omega_t)_{t\geq0}$
is a family of K\"ahler forms on the same complex manifold $S$,
smooth up to $t=0$.

Fix $x\in S$ and choose holomorphic coordinates $\zeta$ near $x$ and
$w$ near $b(x)$. Write $\det_\zeta h$ for the determinant of the Hermitian
matrix of $h$ in the $\zeta$-coordinates, and similarly for $w$.
On a sufficiently small neighborhood of $x$ we have
\[
    \det\nolimits_\zeta\widehat h_t
    =\bigl((\det\nolimits_w h_t)\circ b\bigr)
       \left|\det\left(\frac{\partial(w^i\circ b)}{\partial\zeta^j}
                   \right)_{i,j=1}^{\ell}\right|^2 .
\]
Since the complex Jacobian determinant of $b$ is holomorphic and
nowhere zero, the logarithm of its squared modulus is pluriharmonic.
Taking logarithms and applying $-\sq\partial\bpartial$ gives
$\Ric(\widehat\omega_t)=b^*\Ric(\omega_t)$, since holomorphic
pullback commutes with $\partial$ and $\bpartial$. This calculation
applies to any local biholomorphism.

By definition of $\widehat h_t$, $(db)_x$ sends a
$\widehat h_t$-unitary basis of $T_x^{1,0}S$ to an $h_t$-unitary
basis of $T_{b(x)}^{1,0}S$. Thus for every $(1,1)$-form $A$ on $S$,
\[
    \operatorname{tr}_{\widehat\omega_t}(b^*A)
    =(\operatorname{tr}_{\omega_t}A)\circ b .
\]
Since $b$ is independent of $t$, $\partial_t\widehat\omega_t
=b^*(\partial_t\omega_t)$. Taking $A=\Ric(\omega_t)$ and using
$b^*\omega_{g_S}=\omega_{g_S}$ and~\eqref{eq:flow-on-S}, we obtain
\[
\begin{aligned}
    \widehat\omega_0&=\omega_{g_S},&
    \partial_t\widehat\omega_t&=-\Ric(\widehat\omega_t),\\
    0&<\widehat\omega_t\leq\omega_{g_S},&
    R_{\widehat\omega_t}&=R_{\omega_t}\circ b\geq0 .
\end{aligned}
\]
Pulling back $\omega_{g_S}^\ell=e^{\rho(\cdot,t)}\omega_t^\ell$
and using $b^*\omega_{g_S}^\ell=\omega_{g_S}^\ell$ gives
\[
    \widehat\rho(z,t):=
    \log\frac{\omega_{g_S}^\ell(z)}{\widehat\omega_t^\ell(z)}
    =\rho(b(z),t).
\]

(9) To apply~\cite[Proposition~2.13]{hexagon:2612.01283v2}, we need
the ball-average bound for both flows at the same center $o$.
Fix a finite $T>0$ and denote the displacement of $o$ under $b$ by
$d_b=d_{g_S}(o,b(o))$. For each radius $L\geq1$, the isometry
property and the triangle inequality give
\[
    b^*dV_{g_S}=dV_{g_S},\qquad
    b(B_{g_S}(o,L))=B_{g_S}(b(o),L)\subseteq B_{g_S}(o,L+d_b).
\]
For $0\leq t\leq T$, change variables by $y=b(z)$, use $\rho\geq0$
to enlarge the integration domain and apply~\eqref{eq:initial-average}
at radius $L+d_b\geq1$. We obtain
\begin{align*}
    &\frac{1}{\operatorname{Vol}_{g_S} B_{g_S}(o,L)}
       \int_{B_{g_S}(o,L)}\widehat\rho(z,t)\,dV_{g_S}(z)\\
    &\qquad=\frac{1}{\operatorname{Vol}_{g_S} B_{g_S}(o,L)}
       \int_{B_{g_S}(b(o),L)}\rho(y,t)\,dV_{g_S}(y)\\
    &\qquad\leq C_T\,(L+d_b)
        \frac{\operatorname{Vol}_{g_S} B_{g_S}(o,L+d_b)}
             {\operatorname{Vol}_{g_S} B_{g_S}(o,L)}\\
    &\qquad\leq C_T L\left(1+\frac{d_b}{L}\right)^{2\ell+1}
        \leq C_T L(1+d_b)^{2\ell+1} .
\end{align*}
Indeed, $\HBSC(\omega_{g_S})\geq0$ gives $\Ric_{G_S}\geq0$
by~\eqref{eq:real-complex-ricci}. Since $G_S$ is complete of real
dimension $2\ell$, Bishop--Gromov comparison~\cite{Petersen16}
bounds the volume ratio of the two balls centered at $o$ by
$(1+d_b/L)^{2\ell}$. The remaining
factor $L+d_b=L(1+d_b/L)$ gives the exponent $2\ell+1$, and
$L\geq1$ gives the last inequality.

(10) In the notation of~\cite[Proposition~2.13]{hexagon:2612.01283v2},
take $I=[0,\infty)$ and label the two flows and their logarithmic
volume losses by
\[
    \omega_t^{(1)}=\omega_t,\quad \rho^{(1)}=\rho,\qquad
    \omega_t^{(2)}=\widehat\omega_t,\quad \rho^{(2)}=\widehat\rho .
\]
By (7) and (8), both flows start from $\omega_{g_S}$ and satisfy
the metric and complex scalar curvature bounds in parts (1) and (2)
of that proposition. For each finite $T>0$, take the supremum over
$t\in[0,T]$ in (9). Together with~\eqref{eq:initial-average}, this
verifies the ball-average bound in part (3),
namely~\cite[(2.65)]{hexagon:2612.01283v2}, with
\[
    C_{1,T}=C_T,\qquad C_{2,T}(b)=C_T(1+d_b)^{2\ell+1}.
\]
Both constants are independent of $L$ and $t\in[0,T]$. The second
depends on $b$ only through $d_b$, which is allowed since we apply
uniqueness separately for each $b$. The weight condition is imposed
only on the common initial data $(S,\omega_{g_S},o,\psi)$ and was
verified in (6). Thus $b^*\omega_t=\omega_t$ for all $t\geq0$,
without assuming $b(o)=o$ or $\psi\circ b=\psi$.
Taking $b=b_\gamma$, a holomorphic isometry
of $(S,\omega_{g_S})$ by Step~2(3), yields
\begin{equation}\label{eq:deck-invariance}
    b_\gamma^*\omega_t=\omega_t
          \qquad(\gamma\in\Gamma,\ t\geq0).
\end{equation}

\subsection{Exclusion of a flat factor at small positive times}

\kh\par\nopagebreak
\textbf{Step 5. Positive definiteness of the Ricci form at $o$.}\par\nopagebreak
(11) By Step~2(3), $\Pi^*g$ is the product of $g_K$ and $g_S$.
In product coordinates its matrix is block diagonal, with each
block depending only on its own factor. Thus the logarithm of the
determinant splits as a sum. Applying $-\sq\partial\bpartial$ and
using Step~4(8) for the local biholomorphism $\Pi$, we obtain
\[
    \Pi^*\Ric(\omega_g)=\Ric(\Pi^*\omega_g)
       =P_K^*\Ric(\omega_{g_K})+P_S^*\Ric(\omega_{g_S}).
\]
If $K$ is a point, we omit the $K$-block and the corresponding terms.

Recall that $x_p=(\kappa_p,o)\in\Pi^{-1}(p)$. For $0\ne V\in T_o^{1,0}S$,
put $\widetilde V=(0,V)\in T_{x_p}^{1,0}(K\times S)$ and
$V'=(d\Pi)_{x_p}\widetilde V$. Since $\Pi$ is locally biholomorphic,
$V'$ is a nonzero vector in $T_p^{1,0}M$. We have
$(dP_K)_{x_p}\widetilde V=0$ and $(dP_S)_{x_p}\widetilde V=V$.
Evaluating the Hermitian forms associated with the pullbacks above
on $(\widetilde V,\widetilde V)$ and using hypothesis (ii), we obtain
\[
    \Ric(\omega_{g_S})_o^{\mathrm H}(V,V)
       =\Ric(\omega_g)_p^{\mathrm H}(V',V')>0 .
\]

(12) Since $\ell\geq1$, the fixed unit sphere
$\Sigma_o=\{V\in T_o^{1,0}S:|V|_{g_S}=1\}$ is nonempty and compact.
By (11),
\[
    \lambda_o:=\min_{V\in\Sigma_o}
        \Ric(\omega_{g_S})_o^{\mathrm H}(V,V)>0 .
\]
By Step~3(7), $h_t\to g_S$ in $C^2$ on compact subsets of $S$
as $t\downarrow0$. In fixed holomorphic coordinates near $o$, the
local Ricci formula therefore gives coefficientwise convergence of
$\Ric(\omega_t)_o$ to $\Ric(\omega_{g_S})_o$. Since the components
of $V$ are uniformly bounded on $\Sigma_o$, we obtain
\[
    \lim_{t\downarrow0}\sup_{V\in\Sigma_o}
    \left|\Ric(\omega_t)_o^{\mathrm H}(V,V)
         -\Ric(\omega_{g_S})_o^{\mathrm H}(V,V)\right|=0 .
\]
Choose $\varepsilon_o>0$, depending only on $\lambda_o$ and the flow
near $(o,0)$, so that the supremum is at most $\lambda_o/2$ on
$[0,\varepsilon_o]$.

For these times, $\Ric(\omega_t)_o^{\mathrm H}(V,V)\geq\lambda_o/2$
for every $V\in\Sigma_o$. By homogeneity,
\begin{equation}\label{eq:positive-at-o}
    \Ric(\omega_t)_o\geq\tfrac12\lambda_o(\omega_{g_S})_o
          \qquad (0\leq t\leq\varepsilon_o).
\end{equation}
At $o$, the same $\varepsilon_o$ works for all directions,
including those depending on $t$.

\textbf{Step 6. The de Rham decomposition at a small positive time.}\par\nopagebreak
(13) Fix any $t_0\in(0,\varepsilon_o]$. By Step~1(2), $S$ is simply
connected. By Step~3(6)--(7), $(S,\omega_{g_S},o,\psi)$ satisfies the
hypotheses of~\cite[Theorem~2.1]{hexagon:2612.01283v2} and $h_t$ is
a flow given by that theorem.
Thus~\cite[Proposition~3.1(1)]{hexagon:2612.01283v2} gives a
biholomorphic isometry
\[
    F_{t_0}\colon
    (\C^k,\omega_{\mathrm{Euc}})\times
    \prod_{\alpha=1}^r(S_\alpha,\omega_{g_\alpha})\longrightarrow(S,\omega_{t_0}).
\]
Here $k,r$ are nonnegative integers. We suppress the dependence of
$k,r$, the factors and their metrics on $t_0$. We use
$\omega_{\mathrm{Euc}}=\sq\sum_{i=1}^k dz^i\wedge d\bar z^i$.
We interpret $\C^0$ and an empty product as a point. Writing
$d_\alpha=\dim_{\C}S_\alpha\geq1$, we have $\ell=k+\sum_{\alpha=1}^r d_\alpha$.

Suppose $k>0$. At $y_o=F_{t_0}^{-1}(o)$ choose a nonzero $(1,0)$
vector $U$ tangent to the $\C^k$-slice through $y_o$. In product
coordinates the Hermitian matrix of $F_{t_0}^*h_{t_0}$ is block
diagonal with Euclidean block $I_k$. Each remaining block depends
only on its own factor. Thus the logarithm of the determinant is
independent of the standard Euclidean coordinates $z^1,\ldots,z^k$.
By the local Ricci formula,
$U\in\ker\Ric(F_{t_0}^*\omega_{t_0})_{y_o}$.
Set $W=(dF_{t_0})_{y_o}U\in T_o^{1,0}S$. Since $F_{t_0}$ is
biholomorphic, $W\ne0$. By the pullback identity in Step~4(8)
and~\eqref{eq:positive-at-o},
\[
\begin{aligned}
    0&=\Ric(F_{t_0}^*\omega_{t_0})_{y_o}^{\mathrm H}(U,U)
      =\Ric(\omega_{t_0})_o^{\mathrm H}(W,W)\\
     &\geq\tfrac12\lambda_o |W|_{g_S}^2>0 ,
\end{aligned}
\]
a contradiction. Thus $k=0$ and, since $\ell\geq1$, $r\geq1$ for
every such $t_0$. Steps~7 and~8 use this same slice and decomposition.

(14) By~\cite[Proposition~3.1(2)]{hexagon:2612.01283v2}, each
$(S_\alpha,\omega_{g_\alpha})$ is simply connected, complete and
noncompact. The associated Riemannian metric $G_\alpha$ is nonflat
and its real holonomy representation is irreducible.
Thus~\cite[Proposition~3.6(2)]{hexagon:2612.01283v2} applies to
each such factor of $(S,\omega_{t_0})$ and gives strictly positive HBSC.

Put $P=\prod_{\alpha=1}^r S_\alpha$ and identify $\C^0\times P$ with
$P$. Write $F=F_{t_0}$ and $g_P=F^*h_{t_0}$. Then
\begin{equation}\label{eq:positive-product}
\begin{aligned}
    F&\colon P\longrightarrow S,&
    F^*\omega_{t_0}&=\omega_{g_P}
                     =\sum_{\alpha=1}^r\operatorname{pr}_\alpha^*\omega_{g_\alpha},\\
    \HBSC(\omega_{g_\alpha})&>0\quad(1\leq\alpha\leq r),&
    \ell&=\sum_{\alpha=1}^r d_\alpha .
\end{aligned}
\end{equation}
Here $\operatorname{pr}_\alpha\colon P\to S_\alpha$ is the projection.
Thus Lemma~\ref{lem:product} applies to every holomorphic isometry
of $(P,\omega_{g_P})$. For $r>1$, the bisectional curvature between
distinct factors vanishes by~\eqref{eq:product-curvature}.
The conclusion $k=0$ concerns the isometric splitting at $t_0$ and
is compatible with the biholomorphisms $S_\alpha\simeq\C^{d_\alpha}$
obtained in Step~8.

\subsection{Triviality of the fundamental group}

\kh\par\nopagebreak
\textbf{Step 7. A compact invariant set for each cyclic subgroup.}\par\nopagebreak
(15) Fix $\gamma\in\Gamma$ and put $u_\gamma=F^{-1}\circ b_\gamma\circ F$.
By Step~2(3) and Step~6, $u_\gamma$ is a biholomorphism of $P$.
Since $F\circ u_\gamma=b_\gamma\circ F$,
\eqref{eq:deck-invariance} and~\eqref{eq:positive-product} give
\[
    u_\gamma^*\omega_{g_P}=F^*b_\gamma^*\omega_{t_0}
    =F^*\omega_{t_0}=\omega_{g_P}.
\]
Thus $u_\gamma$ is a holomorphic isometry. By Lemma~\ref{lem:product}(3),
the orbit of $x=F^{-1}(o)$ under $u_\gamma$ has compact closure in $P$.
Since $F$ is a homeomorphism and $F(u_\gamma^q(x))=b_\gamma^q(o)$
for every $q\in\Z$, we have
\[
    D_\gamma:=\operatorname{cl}_S\{b_\gamma^q(o):q\in\Z\}
    =F\bigl(\operatorname{cl}_P\{u_\gamma^q(x):q\in\Z\}\bigr).
\]
Hence $D_\gamma$ is compact and contains $o$. The homeomorphism
$b_\gamma$ maps the orbit of $o$ onto itself by shifting $q$ to $q+1$,
so $b_\gamma(D_\gamma)=D_\gamma$.

(16) For $q\in\Z$, Step~2(3) and (15) give
$b_{\gamma^q}(D_\gamma)=b_\gamma^q(D_\gamma)=D_\gamma\ne\varnothing$.
Hence
\[
    \langle\gamma\rangle\subseteq
    \{\delta\in\Gamma:b_\delta(D_\gamma)\cap D_\gamma\ne\varnothing\}.
\]
Since $D_\gamma$ is compact in the fixed topology of $S$, the set on
the right is finite by~\eqref{eq:deck-proper}. This bound counts elements
of $\Gamma$, so $\langle\gamma\rangle$ is finite without assuming that
$\delta\mapsto b_\delta$ is injective. By~\eqref{eq:torsion},
$\gamma=\id_{K\times S}$. Since $\gamma$ was arbitrary, $\Gamma$ is
trivial. By Step~2(5), $\pi_1(M,p)\simeq\Gamma$, proving
Theorem~\ref{thm:main-restated}(1).

\subsection{The biholomorphic splitting}

\kh\par\nopagebreak
\textbf{Step 8. Uniformizing the factors for the original complex structure.}\par\nopagebreak
(17) By Step~2(5), $\Gamma$ acts transitively on each fiber of
$\Pi\colon K\times S\to M$. Since $\Gamma$ is trivial by Step~7,
each fiber is a singleton. Thus $\Pi$ is bijective, and its local
holomorphic inverses agree on overlaps to give the global inverse
$\Pi^{-1}\colon M\to K\times S$.

Since $M$ is simply connected,~\cite[Theorem~1.5]{hexagon:2612.01283v2}
applies directly. To retain the compact factor $K$ in~\eqref{eq:initial-product},
we construct $\Phi$ explicitly.

(18) By Step~6, each $S_\alpha$ is noncompact of complex dimension
$d_\alpha\geq1$ and carries a smooth complete K\"ahler metric $g_\alpha$
with $\HBSC(\omega_{g_\alpha})>0$. For each $1\leq\alpha\leq r$,
\cite[Theorem~1.1]{OpenAI26} gives a biholomorphism
$\varphi_\alpha\colon S_\alpha\to\C^{d_\alpha}$. Since
$\sum_{\alpha=1}^r d_\alpha=\ell$,
we identify $\prod_{\alpha=1}^r\C^{d_\alpha}$ with $\C^\ell$ by
concatenating coordinates.

By Step~3(7), the flow leaves the complex structure of $S$ fixed.
Thus $F=F_{t_0}\colon P\to S$ in~\eqref{eq:positive-product} is biholomorphic
for the original complex structure of $S$, and
\[
    \varphi=(\varphi_1\times\cdots\times\varphi_r)\circ F^{-1}
              \colon S\longrightarrow\C^\ell
\]
is a biholomorphism with inverse
$\varphi^{-1}=F\circ(\varphi_1^{-1}\times\cdots\times\varphi_r^{-1})$.
Consequently
\begin{equation}\label{eq:final-splitting}
    \Phi=(\id_K\times\varphi)\circ\Pi^{-1}
         \colon M\longrightarrow K\times\C^\ell
\end{equation}
is a biholomorphism with inverse $\Phi^{-1}=\Pi\circ(\id_K\times\varphi^{-1})$.
By Step~1(2), $K$ is a simply connected compact Hermitian symmetric
space, possibly a point, and $\ell=n-\dim_{\C}K\geq1$.
This proves Theorem~\ref{thm:main-restated}(2) and hence Theorem~\ref{E}.\qed

\newpage

\noindent\textbf{Declaration of AI use.} The author  used ChatGPT 6.3 to assist in preparing this note.

\kh

\end{document}